\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Short answers to questions about domination in graphs and tournaments}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\pack}{L_2^t}
\newcommand{\dom}{\gamma_2^t}
\newcommand{\TR}{\operatorname{TR}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\ir}{\operatorname{ir}}
\newcommand{\QR}{\mathrm{QR}}
\newcommand{\file}[1]{\texttt{#1}}
\tikzset{num/.style={circle,draw,fill=white,minimum size=15pt,inner sep=0pt,font=\small}}

\title[Short answers to questions about domination]{Short answers to questions about domination in graphs and tournaments}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
We answer questions from five papers on domination in graphs, digraphs and tournaments. (1) An unfolding graph need not be
strong unfolding. The smallest connected example has six vertices. This is Problem 1 of Kratochv\'il, Manuel, Miller and
Proskurowski. (2) The total 2-limited packing number of a digraph can be larger than its total 2-domination number, as asked
by Mojdeh and Samadi. It is at most $4/3$ of it, and this factor is best possible. (3) For $1\le j\le k\le j(1+d)$ and
$d\ge1$ there is a graph with minimum degree $d$ that has an efficient $(j,k)$-dominating function but no efficient
$(j-1,k)$-dominating function, and all inequalities between the $(j,k)$-domination numbers can be strict. This answers two
questions of Klostermeyer, MacGillivray, Mohammadian Semnani and Piri. (4) Deleting an edge increases the broadcast
domination number $b$ of a graph by at most $\max\{1,b-1\}$, and this is sharp for every $b$. This and the bound for added
edges answer a question of Sen and Kola. (5) Reid, McRae, S. M. Hedetniemi and S. T. Hedetniemi asked whether the upper
domination number of a tournament can be larger than its largest transitive subtournament. For tournaments with $n$ vertices
this happens if and only if $n\ge14$.
\end{abstract}

\maketitle

\section{Introduction}

This paper collects short answers to questions from five papers on domination in graphs, digraphs and tournaments. The
questions are independent of each other. Every section can be read alone. It contains the definitions, the question and a
complete proof. Table~\ref{tab:overview} gives an overview.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}l@{\quad}l@{\quad}l@{\quad}l@{}}
\toprule
Section & Source & Question & Answer\\
\midrule
\ref{sec:unfolding} & Kratochv\'il, Manuel, Miller, & Is every unfolding graph & No. Connected examples\\
 & Proskurowski \cite{KMMP}, & strong unfolding? & have at least $6$ vertices.\\
 & Problem 1 & & \\
\addlinespace
\ref{sec:packing} & Mojdeh, Samadi \cite{MS}, & Is the total $2$-limited packing & No, but it is at most\\
 & Problem 1 & number at most the total & $4/3$ of it. Examples have\\
 & & $2$-domination number? & at least $5$ vertices.\\
\addlinespace
\ref{sec:efficient} & Klostermeyer and others \cite{KMSP}, & Can all inequalities between & Yes (easy).\\
 & Question 1.2 & the numbers $\gamma_{(j,l)}$ be strict? & \\
 & Question 2.2 & Can a graph be efficient for $(j,k)$ & Yes, in all possible\\
 & & but not for $(j-1,k)$? & cases.\\
\addlinespace
\ref{sec:broadcast} & Sen, Kola \cite{SK}, & How much can one edge change the & Sharp bounds in terms\\
 & Problem 1 & broadcast domination number? & of this number.\\
\addlinespace
\ref{sec:tournaments} & Reid and others \cite{RMHH}, & Is there a tournament with & Yes, with $n$ vertices if\\
 & Problem 8 & $\TR(T)<\Gamma(T)$? & and only if $n\ge14$.\\
 & Problems 6 and 7 & Can $\tr(T)-\gamma(T)$, $\TR(T)-\tr(T)$ & Yes (easy).\\
 & & be arbitrarily large? & \\
 & Problem 4, first half & Least order with $\ir(T)=4$? & $19$ (contained in \cite{RMHH}).\\
\bottomrule
\end{tabular}
\caption{The questions and the answers.}
\label{tab:overview}
\end{table}

Most of these questions fall to a small example. The answers to Question 1.2 of \cite{KMSP} and to Problems 6 and 7 of
\cite{RMHH} are easy, and the first half of Problem 4 follows from two statements in \cite{RMHH} itself. We include them for
completeness. The result with the most substance is Theorem~\ref{thm:tournaments} on tournaments. The proof that $14$
vertices are needed is a counting argument with $20$ triples.

We state the questions in our own notation and mostly in our own words, with their numbers and pages in the sources. All
graphs and digraphs are finite, and $N[v]$ is the closed neighborhood of a vertex $v$ of a graph, that is, $v$ together with
its neighbors. No proof uses a computer. Section~\ref{sec:programs} lists the few statements that rest on a computation, and
Section~\ref{sec:open} says what stays open.

\section{Unfolding graphs}\label{sec:unfolding}

\subsection*{The question}
Let $G$ be a graph and $k\ge1$. A set $C$ of vertices is \emph{$k$-fold dominating} if $|N[v]\cap C|\ge k$ for every vertex
$v$. For $k=1$ these are the dominating sets. The union of $k$ disjoint dominating sets is $k$-fold dominating, but a
$k$-fold dominating set need not be such a union: the four vertices of a cycle $C_4$ form a $3$-fold dominating set, and
every dominating set of $C_4$ has at least two elements. Kratochv\'il, Manuel, Miller and Proskurowski \cite{KMMP} call $G$
\emph{unfolding} if for every $k\ge1$ every $k$-fold dominating set of $G$ can be partitioned into $k$ dominating sets. The
second notion allows repetitions. Let $x$ be a vector that assigns a nonnegative integer $x(v)$ to every vertex $v$, and let
$x(N)=\sum_{v\in N}x(v)$ for a set $N$ of vertices. The graph $G$ is \emph{strong unfolding} if for every $k\ge1$ and every
$x$ with
\begin{equation}\label{eq:fold}
  x(N[v])\ge k\qquad\text{for all vertices $v$}
\end{equation}
there are $k$ dominating sets, not necessarily different, such that every vertex $v$ lies in at most $x(v)$ of them. For
vectors with entries $0$ and $1$ this is the condition for unfolding graphs, because superfluous vertices can be added to one
of the dominating sets. So strong unfolding graphs are unfolding. Problem 1 of \cite[p.~284]{KMMP} reads:
\begin{quote}
\emph{Does unfolding imply strong unfolding?}
\end{quote}
The answer is no.

\begin{theorem}\label{thm:plus}
Let $F$ be a graph that is not strong unfolding. Let $F^+$ be the graph that is obtained from $F$ by adding a vertex $y$ that
is joined to all vertices of $F$ and a vertex $w$ that is joined only to $y$. Then $F^+$ is unfolding, but not strong
unfolding.
\end{theorem}

For example, the cycle $C_4$ is not unfolding, hence not strong unfolding. So the graph $C_4^+$ with six vertices in
Figure~\ref{fig:unfolding} is unfolding but not strong unfolding. The numbers in the figure show this directly. Every closed
neighborhood has weight at least $3$. Since $y$ has the multiplicity $0$, three dominating sets as in the definition would
need at least two vertices on the cycle each, but there are only four.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95]
\draw (-1.7,-1.4) -- (1.7,-1.4) -- (1.7,1.4) -- (-1.7,1.4) -- (-1.7,-1.4);
\draw (-1.7,-1.4) -- (1.7,1.4);
\draw (-1.7,1.4) -- (1.7,-1.4);
\draw (0,0) -- (0,0.9);
\node[num] at (-1.7,1.4) {$1$};
\node[num] at (1.7,1.4) {$1$};
\node[num] at (1.7,-1.4) {$1$};
\node[num] at (-1.7,-1.4) {$1$};
\node[num] at (0,0) {$0$};
\node[num] at (0,0.9) {$3$};
\node at (0.6,0) {$y$};
\node at (0.52,0.95) {$w$};
\end{tikzpicture}
\caption{The graph $C_4^+$ with the multiplicities $x(v)$ for $k=3$.}
\label{fig:unfolding}
\end{figure}

\begin{proof}
Let $C$ be a $k$-fold dominating set of $F^+$. Since $N[w]=\{y,w\}$, we have $k\le2$, and for $k=1$ there is nothing to show.
Let $k=2$. Then $y,w\in C$. Let $v$ be a vertex of $F$. The set $N[v]$ contains at least two elements of $C$. One of them is
$y$, and $w$ is not in $N[v]$, so there is one in $F$. Hence $C\setminus\{y\}$ dominates all vertices of $F$. It also
dominates $y$ and $w$, because it contains $w$. The set $\{y\}$ is dominating as well. So $C$ is the union of two disjoint
dominating sets, and $F^+$ is unfolding.

There are a number $k$ and a vector $x$ on $F$ that satisfy \eqref{eq:fold}, but for which there are no $k$ dominating sets
of $F$ as in the definition. We put $x(y)=0$ and $x(w)=k$. Then \eqref{eq:fold} holds in $F^+$. Suppose that there are $k$
dominating sets of $F^+$ such that every vertex $v$ lies in at most $x(v)$ of them. None of them contains $y$, so in each of
them the vertices of $F$ are dominated by vertices of $F$. We remove $w$ and get $k$ dominating sets of $F$, a contradiction.
So $F^+$ is not strong unfolding.
\end{proof}

If the graph need not be connected, there is an even simpler example: a cycle $C_4$ and an isolated vertex $w$. It is
unfolding, because $N[w]=\{w\}$ leaves only $k=1$. With multiplicity $1$ on the cycle and $x(w)=3$ we see that it is not
strong unfolding. A computer search shows that this is the only example with at most five vertices, and that $C_4^+$ is the
only connected example with at most six vertices.

\begin{remark}\label{rem:hereditary}
Problem $1'$ of \cite{KMMP} asks whether the implication is true for graphs all of whose induced subgraphs are unfolding.
This stays open. A complete search found no counterexample with at most nine vertices. In the language of clutters, strong
unfolding means that the family of the minimal dominating sets of $G$ has the max-flow min-cut property, and for unfolding
graphs the same min-max equality is required only for the weights $0$ and $1$. According to the replication conjecture of
Conforti and Cornu\'ejols (see \cite{AS}) the weights $0$, $1$ and $\infty$ are enough for every clutter. In the proof above
the multiplicity $x(w)=k$ plays the role of the weight $\infty$.
\end{remark}

\section{Total 2-limited packings in digraphs}\label{sec:packing}

\subsection*{The question}
In this section a digraph has no loops and no parallel arcs, but there may be arcs in both directions between two vertices.
We write $u\to v$ for an arc from $u$ to $v$, and then $u$ is an in-neighbor of $v$ and $v$ is an out-neighbor of $u$. Two
vertices are \emph{adjacent} if there is an arc between them, in one or both directions. Let $D$ be a digraph without
isolated vertices. A set $S$ of vertices is a \emph{total $2$-dominating set} if every vertex outside $S$ has at least two
in-neighbors in $S$ and every vertex in $S$ is adjacent to a vertex in $S$. A set $B$ of vertices is a \emph{total
$2$-limited packing} if every vertex outside $B$ has at most two out-neighbors in $B$ and every vertex in $B$ is adjacent to
at most one vertex in $B$. Let $\dom(D)$ be the least size of a total $2$-dominating set and $\pack(D)$ the largest size of a
total $2$-limited packing. Mojdeh and Samadi introduced these two numbers and proved that $\pack(D)\le\dom(D)$ if the
underlying graph of $D$ is a tree \cite[Theorem 6]{MS}. Problem 1 of \cite[p.~604]{MS} asks whether this inequality holds for
every digraph without isolated vertices. It does not, but a weaker one does.

\begin{theorem}\label{thm:packing}
\begin{enumerate}
\item[(a)] Every digraph $D$ without isolated vertices satisfies $\pack(D)\le\frac43\,\dom(D)$.
\item[(b)] For every $t\ge1$ there is a connected digraph with $5t$ vertices, $\dom(D)=3t$ and $\pack(D)=4t$.
\end{enumerate}
\end{theorem}

The first version of this paper was made public on 25 December 2026. Two days later a preprint of He \cite{He} appeared, which also answers
the problem with no and has the same factor $\frac43$. It shows in addition that the difference $\pack(D)-\dom(D)$ is at most one fifth of
the number of vertices.

For $t=1$ we get the digraph on the left of Figure~\ref{fig:packing}, two transitive triangles with a common vertex. The set
$\{z,y_1,y_2\}$ is total $2$-dominating, and $\{x_1,x_2,y_1,y_2\}$ is a total $2$-limited packing.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=stealth,scale=1]
\node[num] (y1) at (-1.8,0.9) {$y_1$};
\node[num] (x1) at (-1.8,-0.9) {$x_1$};
\node[num] (z) at (0,0) {$z$};
\node[num] (y2) at (1.8,0.9) {$y_2$};
\node[num] (x2) at (1.8,-0.9) {$x_2$};
\draw[->] (y1) -- (z);
\draw[->] (y2) -- (z);
\draw[->] (z) -- (x1);
\draw[->] (z) -- (x2);
\draw[->] (y1) -- (x1);
\draw[->] (y2) -- (x2);
\node[num] (u) at (4.5,0.7) {$u$};
\node[num] (v) at (8.7,0.7) {$v$};
\draw[->] (u) -- (v);
\node at (6.6,0) {is replaced by};
\node[num] (uu) at (4.5,-0.7) {$u$};
\node[num] (xx) at (5.9,-0.7) {$x$};
\node[num] (yy) at (7.3,-0.7) {$y$};
\node[num] (vv) at (8.7,-0.7) {$v$};
\draw[->] (uu) -- (xx);
\draw[->] (yy) -- (xx);
\draw[->] (yy) -- (vv);
\end{tikzpicture}
\caption{Left: a digraph with $\pack=4$ and $\dom=3$. Right: the construction in the proof of Theorem~\ref{thm:packing}(b).}
\label{fig:packing}
\end{figure}

\begin{proof}
(a) Let $S$ be a total $2$-dominating set and $B$ a total $2$-limited packing. We divide the vertices in these sets into
$S_1=S\setminus B$, $S_2=S\cap B$ and $X=B\setminus S$. A vertex $x\in X$ is not in $S$, so it has at least two in-neighbors
in $S$. At most one of them is in $S_2$, because $x\in B$ is adjacent to at most one vertex in $B$. Let $X_1$ be the set of
all $x\in X$ with an in-neighbor in $S_2$. Then every $x\in X_1$ has at least one in-neighbor in $S_1$, and every $x\in
X\setminus X_1$ has at least two. A vertex in $S_1$ is not in $B$ and has at most two out-neighbors in $B$. We count the arcs
from $S_1$ to $X$ and get
\begin{equation}\label{eq:arcs}
  |X_1|+2\,|X\setminus X_1|\le2\,|S_1| .
\end{equation}
The in-neighbors in $S_2$ of different $x\in X_1$ are different, because a vertex in $S_2\subseteq B$ is adjacent to at most
one vertex in $B$. So $|X_1|\le|S_2|$. By \eqref{eq:arcs} we also have $|X_1|\le2|S_1|$. Hence $3|X_1|\le2|S_1|+2|S_2|=2|S|$,
and with \eqref{eq:arcs} we get
\[
  |B|=|S_2|+|X_1|+|X\setminus X_1|\le|S_2|+|S_1|+\tfrac12|X_1|\le|S|+\tfrac13|S| .
\]

(b) Let $H$ be a connected digraph with $t$ vertices in which every vertex has out-degree $2$ and in-degree at least $1$.
Here we allow loops and parallel arcs. For example, let $H$ have the vertices $1,\dots,t$ and two parallel arcs from every
vertex to the next one in cyclic order. We replace every arc $u\to v$ of $H$ by a path $u\to x\leftarrow y\to v$ with two new
vertices $x$ and $y$. The new digraph $D$ is connected and has $t+2\cdot2t=5t$ vertices. Let $S$ consist of the vertices of
$H$ and of all vertices $y$. Every vertex $x$ has two in-neighbors in $S$, namely $u$ and $y$. Every $y$ is adjacent to a
vertex of $H$, and every vertex of $H$ is adjacent to some $y$, because its in-degree in $H$ is not $0$. So $S$ is a total
$2$-dominating set, and $\dom(D)\le3t$. Let $B$ consist of all vertices $x$ and $y$. The only neighbor of $x$ in $B$ is $y$,
and vice versa. A vertex $u$ of $H$ has exactly two out-neighbors in $B$, namely the vertices $x$ on the two arcs that begin
in $u$. So $B$ is a total $2$-limited packing, and $\pack(D)\ge4t$. With (a) we get $4t\le\pack(D)\le\frac43\dom(D)\le4t$.
Thus $\pack(D)=4t$ and $\dom(D)=3t$.
\end{proof}

The digraph on the left of Figure~\ref{fig:packing} belongs to the digraph $H$ with one vertex and two loops. It is a
smallest example: if $|B|>|S|$ in the proof of (a), then $|X_1|\ge2$, hence $|S_2|\ge2$ and $|S_1|\ge1$, and these are at
least five vertices. If the underlying graph of $H$ has girth $g$, then the underlying graph of $D$ has girth $3g$. So the
inequality $\pack(D)\le\dom(D)$, which is true for trees, fails for digraphs of arbitrarily large girth: let $H$ be a
$4$-regular graph of large girth that is directed along Eulerian tours.

\section{Efficient \texorpdfstring{$(j,k)$}{(j,k)}-dominating functions}\label{sec:efficient}

\subsection*{The questions}
Let $j$ and $k$ be positive integers. For a function $f$ on the vertices of a graph $G$ and a set $X$ of vertices let
$f(X)=\sum_{v\in X}f(v)$. A \emph{$(j,k)$-dominating function} of $G$ is a function $f$ with values in $\{0,1,\dots,j\}$ such
that $f(N[v])\ge k$ for every vertex $v$. It is \emph{efficient} if $f(N[v])=k$ for every $v$. Let $\gamma_{(j,k)}(G)$ be the
least weight $f(V(G))$ of a $(j,k)$-dominating function. These notions are due to Rubalcaba and Slater \cite{RS}.
Klostermeyer, MacGillivray, Mohammadian Semnani and Piri \cite{KMSP} studied them further. A graph with minimum degree $d$
has a $(j,k)$-dominating function if and only if $k\le j(1+d)$ \cite[Proposition 1.1]{KMSP}.

We write the numbers $\gamma_{(j,l)}(G)$ into an array with rows $j$ and columns $l$. In every row the entries do not
decrease from left to right, as far as they exist. In every column they do not increase from top to bottom, and in column $l$
they are constant from row $l$ on. Question 1.2 of \cite[p.~119]{KMSP} asks whether for every $k\ge2$ there is a graph $G_k$
with minimum degree $k$ for which all these inequalities are strict in the rows $1,\dots,k-1$ and in the columns $2,\dots,k$.
In column $l$ this can only refer to the rows $1,\dots,l$. Question 2.2 of \cite[p.~120]{KMSP} asks whether for every pair
$(j,k)$ with $k/(1+\delta)<j\le k$ there is a graph that has an efficient $(j,k)$-dominating function but no efficient
$(j-1,k)$-dominating function. Here $\delta$ is the minimum degree.

\subsection*{The array}
The first question has an easy answer.

\begin{proposition}\label{prop:array}
Let $k\ge2$, and let $G_k$ consist of two complete graphs with $k+1$ vertices that have exactly one vertex in common. Then
$G_k$ has minimum degree $k$, and
\[
  \gamma_{(j,l)}(G_k)=l\quad\text{for }1\le l\le j,\qquad\quad\gamma_{(j,l)}(G_k)=2l-j\quad\text{for }j\le l\le j(k+1).
\]
\end{proposition}

So all inequalities are strict in every row, and in column $l$ they are strict from the first entry that exists down to row
$l$.

\begin{proof}
Let $v$ be the common vertex, and let $A$ and $B$ be the sets of the other vertices of the two complete graphs. A function
$f$ with values in $\{0,\dots,j\}$ is $(j,l)$-dominating if and only if $f(v)+f(A)\ge l$ and $f(v)+f(B)\ge l$. If $l\le j$,
the weight is therefore at least $l$, and $f(v)=l$ is enough. If $l\ge j$, the weight is at least $2l-f(v)\ge2l-j$. Equality
is possible with $f(v)=j$ and $f(A)=f(B)=l-j$, because $l-j\le jk$.
\end{proof}

\subsection*{Efficient functions}

\begin{theorem}\label{thm:efficient}
Let $j$, $k$ and $d$ be integers with $d\ge1$ and $1\le j\le k\le j(1+d)$. There is a connected graph with minimum degree $d$
that has an efficient $(j,k)$-dominating function and has no efficient $(i,k)$-dominating function for any $i<j$.
\end{theorem}

Since $k\le j(1+d)$ is necessary, this covers all possible cases with $d\ge1$. So the answer to Question 2.2 is yes, whether
we think of $\delta$ as given or not. If $(j-1)(1+d)<k$, the theorem is trivial: a complete graph with $d+1$ vertices has an
efficient $(j,k)$-dominating function, and there is no $(j-1,k)$-dominating function at all. Figure~\ref{fig:efficient} shows
an example with $(j-1)(1+d)=k$.

\begin{proof}
Let $N=\max\{k,d\}$. We take three disjoint complete graphs with the vertex sets
\[
  Y=\{y_0,\dots,y_N\},\qquad V=\{v_0,\dots,v_d\},\qquad Z=A\cup\{c_J: J\subseteq\{1,\dots,k\},\ |J|=j\}.
\]
Here $A$ is a nonempty set that is so large that $|Z|\ge d$. Every vertex in $A$ is joined to $y_1,\dots,y_k$. The vertex
$c_J$ is joined to $v_0$ and to the $k-j$ vertices $y_m$ with $m\in\{1,\dots,k\}\setminus J$. There are no other edges. The
graph is connected. The vertices in $Y$ have degree at least $N\ge d$, those in $V$ have degree at least $d$, and $v_1$ has
degree $d$. A vertex in $Z$ has $|Z|-1$ neighbors in $Z$ and at least one more. So the minimum degree is $d$.

Let $f$ be an efficient $(i,k)$-dominating function for some $i$. We show that $f(v_0)=j$. This implies $i\ge j$. The closed
neighborhoods of $y_0$ and $v_1$ are $Y$ and $V$. So $f(Y)=f(V)=k$. For $1\le m\le k$ the closed neighborhood of $y_m$
consists of $Y$ and of vertices in $Z$, and its weight is also $k$. So $f$ is $0$ on these vertices in $Z$. In the same way
$f$ is $0$ on the neighbors of $v_0$ in $Z$. Every vertex in $Z$ is adjacent to one of the vertices $y_1,\dots,y_k,v_0$.
Hence $f=0$ on $Z$, and the closed neighborhoods of the vertices in $Z$ give
\begin{equation}\label{eq:values}
  \sum_{m=1}^kf(y_m)=k,\qquad f(v_0)+\sum_{m\notin J}f(y_m)=k\quad\text{for all }J .
\end{equation}
So $f(v_0)=\sum_{m\in J}f(y_m)$ for every $J$. If $j=k$, this is $f(v_0)=k=j$. If $j<k$ and $m\ne m'$, we can choose $J$ with
$m\in J$ and $m'\notin J$. Replacing $m$ by $m'$ in $J$ does not change the sum, so $f(y_m)=f(y_{m'})$. Thus all numbers
$f(y_1),\dots,f(y_k)$ are equal. By \eqref{eq:values} they are $1$, and $f(v_0)=j$.

Conversely, let $f$ be $1$ on $y_1,\dots,y_k$ and $j$ on $v_0$. On the other vertices of $Y$ and on $Z$ let $f$ be $0$, and
on $v_1,\dots,v_d$ let it have any values in $\{0,\dots,j\}$ with sum $k-j$. This is possible because $0\le k-j\le dj$. Then
$f(Y)=f(V)=k$, a vertex in $A$ has the sum $k\cdot1$ over its closed neighborhood, and $c_J$ has the sum $j+(k-j)$. So $f$ is
an efficient $(j,k)$-dominating function.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.9]
\draw (0,0) -- (-1,1) -- (-1,-1) -- (0,0);
\draw (0,0) -- (-2,0);
\draw (-1,1) -- (-2,0) -- (-1,-1);
\draw (0,0) -- (1,1) -- (1,-1) -- (0,0);
\draw (0,0) -- (2,0);
\draw (1,1) -- (2,0) -- (1,-1);
\fill (0,0) circle (2.2pt);
\fill (-1,1) circle (2.2pt);
\fill (-2,0) circle (2.2pt);
\fill (-1,-1) circle (2.2pt);
\fill (1,1) circle (2.2pt);
\fill (2,0) circle (2.2pt);
\fill (1,-1) circle (2.2pt);
\node at (0,0.4) {$v$};
\draw[rounded corners,dashed] (4.4,-2.1) rectangle (5.6,2.1);
\draw[rounded corners,dashed] (7.4,-2.1) rectangle (8.9,2.1);
\draw[rounded corners,dashed] (10.7,-1.2) rectangle (12.1,2.1);
\draw (5.2,1.6) -- (7.8,1.6);
\draw (5.2,0.6) -- (7.8,0.6);
\draw (5.2,-0.4) -- (7.8,-0.4);
\draw (7.8,-1.6) -- (5.2,1.6);
\draw (7.8,-1.6) -- (5.2,0.6);
\draw (7.8,-1.6) -- (5.2,-0.4);
\draw (7.8,1.6) -- (11.1,1.6);
\draw (7.8,0.6) -- (11.1,1.6);
\draw (7.8,-0.4) -- (11.1,1.6);
\node[num] at (5.2,1.6) {$1$};
\node[num] at (5.2,0.6) {$1$};
\node[num] at (5.2,-0.4) {$1$};
\node[num] at (5.2,-1.6) {$0$};
\node at (4.7,1.6) {$y_3$};
\node at (4.7,0.6) {$y_2$};
\node at (4.7,-0.4) {$y_1$};
\node at (4.7,-1.6) {$y_0$};
\node[num] at (7.8,1.6) {$0$};
\node[num] at (7.8,0.6) {$0$};
\node[num] at (7.8,-0.4) {$0$};
\node[num] at (7.8,-1.6) {$0$};
\node at (8.45,1.85) {$c_{12}$};
\node at (8.45,0.45) {$c_{13}$};
\node at (8.45,-0.6) {$c_{23}$};
\node at (8.35,-1.6) {$a$};
\node[num] at (11.1,1.6) {$2$};
\node[num] at (11.1,0.4) {$1$};
\node[num] at (11.1,-0.7) {$0$};
\node at (11.65,1.6) {$v_0$};
\node at (11.65,0.4) {$v_1$};
\node at (11.65,-0.7) {$v_2$};
\node at (5,2.45) {$Y$};
\node at (8.15,2.45) {$Z$};
\node at (11.4,2.45) {$V$};
\end{tikzpicture}
\caption{Left: the graph $G_3$ of Proposition~\ref{prop:array}. Right: the graph of Theorem~\ref{thm:efficient} for $j=2$, $k=3$,
$d=2$ with an efficient $(2,3)$-dominating function. The vertices in each dashed box form a complete graph.}
\label{fig:efficient}
\end{figure}

\section{Broadcast domination: the effect of one edge}\label{sec:broadcast}

\subsection*{The question}
A \emph{broadcast} on a graph $G$ is a function $f$ that assigns a nonnegative integer to every vertex. A vertex $w$
\emph{hears} $x$ if $f(x)\ge1$ and $d(x,w)\le f(x)$, where $d$ is the distance. The broadcast is \emph{dominating} if every
vertex hears some vertex. The \emph{broadcast domination number} $\gamma_b(G)$ is the least weight $\sum_xf(x)$ of a
dominating broadcast. (In \cite{SK} the value $f(x)$ is at most the eccentricity of $x$. This gives the same number, if one
agrees that an isolated vertex contributes $1$.) Deleting an edge does not decrease $\gamma_b$. It is well known that the
domination number increases by at most $1$ if an edge is deleted. Sen and Kola note that this is not so for $\gamma_b$, and
Problem 1 of \cite[p.~1510]{SK} asks for the largest possible change of $\gamma_b$ when an edge is deleted and when an edge
is added. We answer this in terms of $\gamma_b$ itself.

\begin{theorem}\label{thm:broadcast}
\begin{enumerate}
\item[(a)] Let $e$ be an edge of a graph $G$, and let $b=\gamma_b(G)$. Then $\gamma_b(G-e)-b\le\max\{1,b-1\}$. For every
$b\ge1$ equality holds for some connected graph $G$ and an edge $e$ such that $G-e$ is connected.
\item[(b)] Let $x$ and $v$ be two nonadjacent vertices of a graph $G$ with $c=\gamma_b(G)\ge2$. Then
$c-\gamma_b(G+xv)\le\max\{1,\lfloor(c-1)/2\rfloor\}$. For every $c\ge2$ equality holds for some connected graph $G$.
\end{enumerate}
\end{theorem}

So a single edge can almost double the broadcast domination number.

\begin{proof}[Proof of the bounds]
(a) Let $e=uv$, and let $f$ be a dominating broadcast of $G$ with weight $b$. Let $d$ be the distance in $G$. If a vertex $w$
hears $x$ in $G$ but not in $G-e$, we say that $x$ \emph{loses} $w$. Then every shortest path from $x$ to $w$ in $G$ contains
$e$. If it runs through $e$ from $u$ to $v$, then $d(x,v)=d(x,u)+1$. So the direction depends only on $x$. Let $p$ be the
maximum of $f(x)-d(x,u)$ over all $x$ that lose a vertex in the direction from $u$ to $v$, and let $p=0$ if there is no such
$x$. Let $q$ be the maximum of $f(x)-d(x,v)$ over all $x$ that lose a vertex in the direction from $v$ to $u$, and again $0$
if there is no such $x$. By symmetry we may assume that $p\ge q$. If $p=0$, then nothing is lost, and $f$ is a dominating
broadcast of $G-e$. Let $p\ge1$.

If $x$ loses $w$ in the direction from $u$ to $v$, then $d(x,u)+1+d(v,w)\le f(x)$, and the part of the shortest path that
leads from $v$ to $w$ does not use $e$. So in $G-e$ the distance from $v$ to $w$ is at most $p-1$. In the same way, the
vertices that are lost in the other direction have in $G-e$ distance at most $q-1$ from $u$. On the other hand, let $x$ be a
vertex for which the maximum $p$ is attained. No shortest path from $x$ to $u$ uses $e$, because $v$ is farther away from $x$
than $u$. So every vertex whose distance from $u$ in $G-e$ is at most $p$ still hears $x$ in $G-e$. This settles the vertices
that are lost in the direction from $v$ to $u$, since $q-1<p$. For the others we raise the value at $v$ to
$\max\{f(v),1,p-1\}$. The new broadcast is dominating in $G-e$, and its weight is at most $b+\max\{1,p-1\}$. Since $p\le
f(x)\le b$, this proves the bound.

(b) Let $b=\gamma_b(G+xv)$. By (a) we have $c\le b+\max\{1,b-1\}$. If $b=1$, then $c\le2$ and $c-b\le1$. If $b\ge2$, then
$c\le2b-1$, and $c-b\le c-\frac{c+1}2=\frac{c-1}2$.
\end{proof}

\begin{proof}[Proof of equality]
For $b=1$ in (a) and $c=2$ in (b) we take a cycle $C_4$ and one of its diagonals. The cycle has $\gamma_b=2$, and with the
diagonal it has $\gamma_b=1$.

Let $1\le s<b$. We define a tree $H$, see Figure~\ref{fig:broadcast}. It has two special vertices $x$ and $v$. At $x$ there
begin $b+1$ paths, which have no other vertices in common. We call them $P_1,\dots,P_b$ and $P$. The path $P_i$ has length
$i$, and $P$ has length $b$. In the same way there begin at $v$ paths $P'_1,\dots,P'_s$ with lengths $1,\dots,s$ and a path
$P'$ of length $s$. Finally, the end of $P$ is joined to the end of $P'$ by an edge. So the distance of $x$ and $v$ in $H$ is
$b+s+1$. Let $G=H+xv$. We show that
\begin{equation}\label{eq:spiders}
  \gamma_b(G)=b\qquad\text{and}\qquad\gamma_b(H)=b+s .
\end{equation}
With $s=b-1$ the edge $xv$ of $G$ gives equality in (a). For (b) let $c\ge3$, $s=\lfloor(c-1)/2\rfloor$ and $b=c-s$. Then
$1\le s<b$, and $\gamma_b(H)-\gamma_b(H+xv)=s$.

In $G$ every vertex has distance at most $b$ from $x$, because $1+s\le b$. In $H$ every vertex hears $x$ or $v$ if $f(x)=b$
and $f(v)=s$. So the numbers in \eqref{eq:spiders} are upper bounds. For the lower bounds we use multipackings. A set $M$ of
vertices is a \emph{multipacking} if for every vertex $w$ and every integer $r\ge1$ at most $r$ elements of $M$ have distance
at most $r$ from $w$. Every dominating broadcast $f$ has at least the weight $|M|$, because at most $f(x)$ elements of $M$
hear $x$ (see \cite{BBF}). Let $m_i$ be the end of $P_i$ and $m'_i$ the end of $P'_i$. We claim that $\{m_1,\dots,m_b\}$ is a
multipacking in $G$ and that $\{m_1,\dots,m_b,m'_1,\dots,m'_s\}$ is a multipacking in $H$.

Let $w$ be a vertex and $r\ge1$, and let $n$ be the number of the $m_i$ with distance at most $r$ from $w$. Let $t$ be the
distance of $w$ and $x$. Every path from $w$ to $m_i$ contains $x$, unless $w\ne x$ lies on $P_i$. So the distance is $t+i$,
with at most one exception, which can occur only if $t\ge1$. If $t=0$, then $n\le r$. If $t\ge1$, then
$n\le\max\{r-t,0\}+1\le r$. This proves the claim for $G$.

In $H$ let $t'$ be the distance of $w$ and $v$, and let $n'$ be the number of the $m'_i$ with distance at most $r$ from $w$.
As before, $n\le r$ and $n'\le r$. We have to show that $n+n'\le r$. First let $w\ne x$ lie on one of the paths $P_i$. Then
$t'=t+b+s+1$. If $r\le t'$, then $n'=0$. If $r>t'$, then $n+n'\le b+s<r$. If $w\ne v$ lies on one of the paths $P'_i$, the
argument is the same. In all other cases $w$ lies on the path from $x$ to $v$, so that $t+t'=b+s+1$, and we have
$n\le\max\{r-t,0\}$ and $n'\le\max\{r-t',0\}$. If $n=0$ or $n'=0$, we are done. Otherwise $n+n'\le2r-(b+s+1)$. This is at
most $r$ if $r\le b+s+1$, and for larger $r$ we have $n+n'\le b+s<r$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1]
\draw (0,0) -- (6,0);
\draw (0,0) -- (-0.7,0.75);
\draw (0,0) -- (-2,0);
\draw (0,0) -- (-1.8,-1.35);
\draw (6,0) -- (6.7,0.75);
\draw (6,0) -- (7.6,-0.9);
\draw[dashed] (0,0) .. controls (1.5,1.15) and (4.5,1.15) .. (6,0);
\fill (1,0) circle (1.8pt);
\fill (2,0) circle (1.8pt);
\fill (3,0) circle (1.8pt);
\fill (4,0) circle (1.8pt);
\fill (5,0) circle (1.8pt);
\fill (-1,0) circle (1.8pt);
\fill (-0.6,-0.45) circle (1.8pt);
\fill (-1.2,-0.9) circle (1.8pt);
\fill (6.8,-0.45) circle (1.8pt);
\draw[fill=white] (0,0) circle (3.4pt);
\draw[fill=white] (6,0) circle (3.4pt);
\fill (-0.8,0.65) rectangle (-0.6,0.85);
\fill (-2.1,-0.1) rectangle (-1.9,0.1);
\fill (-1.9,-1.45) rectangle (-1.7,-1.25);
\fill (6.6,0.65) rectangle (6.8,0.85);
\fill (7.5,-1) rectangle (7.7,-0.8);
\node at (0.1,-0.4) {$x$};
\node at (5.9,-0.4) {$v$};
\node at (-1.1,0.95) {$m_1$};
\node at (-2.4,0.25) {$m_2$};
\node at (-2.2,-1.45) {$m_3$};
\node at (7.15,0.95) {$m'_1$};
\node at (8.05,-0.95) {$m'_2$};
\node at (1.5,-0.35) {$P$};
\node at (4.55,-0.35) {$P'$};
\end{tikzpicture}
\caption{The tree $H$ for $b=3$ and $s=2$ with $\gamma_b(H)=5$. With the dashed edge $xv$ the value is $3$. The squares are the elements of the
multipacking.}
\label{fig:broadcast}
\end{figure}

\section{Tournaments}\label{sec:tournaments}

\subsection*{Definitions}
A \emph{tournament} $T$ has exactly one arc between any two vertices. If the arc goes from $u$ to $v$, we say that $u$
\emph{beats} $v$ and write $u\to v$. A set of vertices is \emph{transitive} if its elements can be listed such that each of
them beats all later ones. This is the case if and only if it contains no cyclic triple $u\to v\to w\to u$. Let $\TR(T)$ be
the largest size of a transitive set, and $\tr(T)$ the least size of a transitive set that is not contained in a larger one.
A set $S$ of vertices is \emph{dominating} if every vertex outside $S$ is beaten by an element of $S$. Let $\gamma(T)$ be the
least and $\Gamma(T)$ the largest size of a minimal dominating set, that is, of a dominating set that contains no smaller
one. A vertex $w$ is a \emph{private neighbor} of $s\in S$ if $w=s$ or $s\to w$, and if $w$ is not in $S\setminus\{s\}$ and
is not beaten by an element of $S\setminus\{s\}$. A set $S$ is \emph{irredundant} if each of its elements has a private
neighbor. A dominating set is minimal if and only if it is irredundant. Let $\ir(T)$ be the least size of an irredundant set
that is not contained in a larger one. All these numbers are studied by Reid, McRae, S. M. Hedetniemi and S. T. Hedetniemi in
\cite{RMHH}. For a prime $q\equiv3$ modulo $4$ the \emph{quadratic residue tournament} $\QR_q$ has the vertices
$0,1,\dots,q-1$, and $i$ beats $i+a$ modulo $q$ for every nonzero square $a$ modulo $q$. In $\QR_7$ vertex $i$ beats $i+1$,
$i+2$ and $i+4$.

\subsection*{Problem 8}
For transitive tournaments $\Gamma(T)=1$ and $\TR(T)$ is the number of vertices. Problem 8 of \cite[p.~171]{RMHH} asks
whether there is a tournament with $\TR(T)<\Gamma(T)$.

\begin{theorem}\label{thm:tournaments}
There is a tournament $T$ with $n$ vertices and $\TR(T)<\Gamma(T)$ if and only if $n\ge14$.
\end{theorem}

For large $n$ such tournaments are easy to find with the construction below. The number $14$ comes from the next lemma, which is
false for seven vertices, as $A=B=\QR_7$ shows.

\begin{lemma}\label{lem:split}
Let $A$ and $B$ be two tournaments with the same vertex set $I$, and let $|I|\le6$. Then $I$ is the union of two disjoint
sets $X$ and $Y$ such that $X$ is transitive in $A$ and $Y$ is transitive in $B$.
\end{lemma}

\begin{proof}
We can add vertices with arbitrary arcs, so let $|I|=6$. In a transitive set with three elements exactly one element beats
the other two. So if the vertices beat $d_1,\dots,d_6$ others in $A$, then $A$ has $\sum_id_i(d_i-1)/2$ transitive triples.
We have $d(d-1)/2\ge2d-3$ for every integer $d$, because $(d-2)(d-3)\ge0$. Since $\sum_id_i=15$, at least
$2\cdot15-6\cdot3=12$ of the $20$ triples are transitive in $A$. In the same way at least $12$ triples are transitive in $B$,
so there are at least $12$ triples whose complement is transitive in $B$. As $12+12>20$, there is a triple $X$ that is
transitive in $A$ and whose complement $Y$ is transitive in $B$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tournaments}, necessity]
Let $T$ be a tournament with $n$ vertices, and let $S$ be a minimal dominating set with $\Gamma(T)$ elements. Every $s\in S$
has a private neighbor. This is $s$ itself or a vertex outside $S$. If $s$ is a private neighbor of itself, then $s$ beats
all other elements of $S$. So there is at most one such element. If there is one, we call it $z$ and put
$S'=S\setminus\{z\}$. Otherwise we put $S'=S$.

For every $s\in S'$ we choose a private neighbor $p(s)$. It lies outside $S$. We have $s\to p(s)$, and $p(s)$ beats all other
elements of $S$, because it is not beaten by them. In particular, different $s$ have different $p(s)$, and
\[
  n\ge|S|+|S'|\ge2\,|S'| .
\]
If $|S'|\ge7$, then $n\ge14$. So let $|S'|\le6$. We show that $\TR(T)\ge\Gamma(T)$.

We apply Lemma~\ref{lem:split} to $I=S'$, where $A$ is the tournament that $T$ induces on $S'$, and $s$ beats $s'$ in $B$ if
$p(s)\to p(s')$ in $T$. This gives a partition of $S'$ into two sets $X$ and $Y$ such that $X$ and $p(Y)=\{p(s):s\in Y\}$ are
transitive in $T$. Every element of $p(Y)$ beats every element of $X$, because $X$ and $Y$ are disjoint. Moreover, if $z$
exists, then every element of $p(Y)$ beats $z$, and $z$ beats every element of $X$. So if we list first the elements of
$p(Y)$, then $z$ if it exists, and then the elements of $X$, every element beats all later ones. This transitive set has
$|Y|+|S\setminus S'|+|X|=|S|=\Gamma(T)$ elements.
\end{proof}

For the other direction we use the following construction. For transitive $A$ it is an example in \cite[p.~169]{RMHH}. Let
$A$ be a tournament with $m$ vertices. The tournament $T(A)$ has two vertices $s_i$ and $p_i$ for every vertex $i$ of $A$,
see Figure~\ref{fig:tournament}. If $i\to j$ in $A$, then $s_i\to s_j$ and $p_i\to p_j$. Moreover $s_i\to p_i$, but $p_i\to
s_j$ for all $j\ne i$. The tournament $T^*(A)$ has one more vertex $z$, which is beaten by all $p_i$ and beats all $s_i$.

In $T(A)$ the set $S$ of all $s_i$ is dominating, and $p_i$ is a private neighbor of $s_i$. So $S$ is a minimal dominating
set. In $T^*(A)$ the set $S\cup\{z\}$ is a minimal dominating set for the same reason, and $z$ is its own private neighbor. A
transitive set of $T(A)$ consists of at most $\TR(A)$ vertices $s_i$ and at most $\TR(A)$ vertices $p_i$. Hence
\begin{equation}\label{eq:double}
\begin{aligned}
  \Gamma(T(A))&\ge m,&\qquad\TR(T(A))&\le2\TR(A),\\
  \Gamma(T^*(A))&\ge m+1,&\TR(T^*(A))&\le\TR(T(A))+1 .
\end{aligned}
\end{equation}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=stealth,scale=0.95]
\node[num] (q0) at (0,1.7) {$0$};
\node[num] (q1) at (1.33,1.06) {$1$};
\node[num] (q2) at (1.66,-0.38) {$2$};
\node[num] (q3) at (0.74,-1.53) {$3$};
\node[num] (q4) at (-0.74,-1.53) {$4$};
\node[num] (q5) at (-1.66,-0.38) {$5$};
\node[num] (q6) at (-1.33,1.06) {$6$};
\foreach \a/\b in {0/1,1/2,2/3,3/4,4/5,5/6,6/0,0/2,1/3,2/4,3/5,4/6,5/0,6/1,0/4,1/5,2/6,3/0,4/1,5/2,6/3}
  \draw[->] (q\a) -- (q\b);
\draw[rounded corners,dashed] (3.3,0.45) rectangle (10.1,1.35);
\draw[rounded corners,dashed] (3.3,-1.35) rectangle (10.1,-0.45);
\foreach \i in {0,1,2,3,4,5,6}
{
  \node[num] (s\i) at (3.8+0.97*\i,0.9) {$s_\i$};
  \node[num] (p\i) at (3.8+0.97*\i,-0.9) {$p_\i$};
  \draw[->] (s\i) -- (p\i);
}
\draw[->,thick] (10.1,-0.9) .. controls (11.1,-0.6) and (11.1,0.6) .. (10.1,0.9);
\node at (11.85,0.2) {all other};
\node at (11.85,-0.2) {arcs};
\node at (6.7,1.75) {$\QR_7$};
\node at (6.7,-1.75) {$\QR_7$};
\end{tikzpicture}
\caption{Left: the tournament $\QR_7$. Right: the tournament $T(\QR_7)$ with $14$ vertices, $\TR=6$ and $\Gamma=7$. Each box contains a copy of $\QR_7$,
and $p_i$ beats $s_j$ for all $j\ne i$.}
\label{fig:tournament}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:tournaments}, sufficiency]
Every $n\ge14$ is the order of $T(A)$ or of $T^*(A)$ for a tournament $A$ with $m=\lfloor n/2\rfloor\ge7$ vertices. By
\eqref{eq:double} it is enough that
\begin{equation}\label{eq:half}
  2\TR(A)<m .
\end{equation}

\emph{The case $m=7$.} Let $A=\QR_7$. The vertices that are beaten by $i$ are $i+1$, $i+2$ and $i+4$, and these form a cyclic
triple $i+1\to i+2\to i+4\to i+1$. In a transitive set with four elements the first one would beat a transitive triple. So
$\TR(\QR_7)=3$, and \eqref{eq:half} holds.

\emph{The case $m\ge9$.} Let $g(m)$ be the least value of $\TR(A)$ for tournaments $A$ with $m$ vertices. Reid and Parker
\cite{RP} found a tournament with $13$ vertices and $\TR=4$: vertex $i$ beats $i+1$, $i+2$, $i+3$, $i+5$, $i+6$ and $i+9$
modulo $13$. Any $m\le13$ of its vertices show that $g(m)\le4$. This is less than $m/2$ for $9\le m\le13$. If we take two
tournaments and let every vertex of the first one beat every vertex of the second one, we see that $g(m+m')\le g(m)+g(m')$.
So $g(14)\le2g(7)\le6<7$ and $g(15)\le g(8)+g(7)\le4+3<\frac{15}2$. For $m\ge16$ we use induction: $g(m)\le
g(m-7)+3<\frac{m-7}2+\frac72=\frac m2$.

\emph{The case $m=8$.} Now \eqref{eq:half} is impossible, because every tournament with eight vertices has a transitive set
with four elements. Let $A$ consist of $\QR_7$ and of a vertex $\infty$ that is beaten by all others. Then $\TR(A)=4$, and
every transitive set of $A$ with four elements contains $\infty$. Suppose that $T(A)$ has a transitive set $U$ with eight
elements. Then $U$ contains four of the vertices $s_i$ and four of the vertices $p_i$. So $U$ contains $s_\infty$, $p_\infty$
and some $s_i$ with $i\ne\infty$. But $s_i\to s_\infty\to p_\infty\to s_i$ is a cyclic triple. Hence $\TR(T(A))\le7$ and
$\TR(T^*(A))\le8$, while $\Gamma(T(A))\ge8$ and $\Gamma(T^*(A))\ge9$.
\end{proof}

\begin{remark}
(i) All such tournaments with $14$ vertices have $\Gamma(T)=7$ and $\TR(T)=6$. Indeed, $S=S'$ has seven elements in this
case, and Lemma~\ref{lem:split} for six of them gives $\TR(T)\ge6$.

(ii) The difference and even the quotient of $\Gamma(T)$ and $\TR(T)$ can be arbitrarily large. Let $A_1=\QR_7$, and let
$A_{r+1}$ be obtained from $\QR_7$ by replacing every vertex by a copy of $A_r$. A transitive set of $A_{r+1}$ meets at most
three of the seven copies. So $A_r$ has $7^r$ vertices and $\TR(A_r)\le3^r$, and \eqref{eq:double} gives
$\Gamma(T(A_r))\ge7^r$ and $\TR(T(A_r))\le2\cdot3^r$.
\end{remark}

\subsection*{Problems 6, 7 and 4}
Problems 6 and 7 of \cite[p.~171]{RMHH} ask whether $\tr(T)-\gamma(T)$ and $\TR(T)-\tr(T)$ can be arbitrarily large. Both
answers are yes, and they are easy. A transitive tournament with $n$ vertices has $\tr(T)=n$ and $\gamma(T)=1$, which settles
Problem 6. There are also strongly connected examples for both problems. Let $A$, $B$ and $C$ be disjoint transitive
tournaments, and let every vertex of $A$ beat every vertex of $B$, every vertex of $B$ beat every vertex of $C$, and every
vertex of $C$ beat every vertex of $A$, see Figure~\ref{fig:blocks}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=stealth,scale=0.95]
\node[circle,draw,minimum size=28pt,inner sep=0pt] (a) at (0,1.5) {$n$};
\node[circle,draw,minimum size=28pt,inner sep=0pt] (b) at (1.6,-0.4) {$n$};
\node[circle,draw,minimum size=28pt,inner sep=0pt] (c) at (-1.6,-0.4) {$n$};
\draw[->,thick] (a) -- (b);
\draw[->,thick] (b) -- (c);
\draw[->,thick] (c) -- (a);
\node at (0.95,1.7) {$A$};
\node at (2.5,-0.4) {$B$};
\node at (-2.5,-0.4) {$C$};
\node[circle,draw,minimum size=28pt,inner sep=0pt] (aa) at (6.5,1.5) {$n$};
\node[circle,draw,minimum size=14pt,inner sep=0pt] (bb) at (8.1,-0.4) {$1$};
\node[circle,draw,minimum size=14pt,inner sep=0pt] (cc) at (4.9,-0.4) {$1$};
\draw[->,thick] (aa) -- (bb);
\draw[->,thick] (bb) -- (cc);
\draw[->,thick] (cc) -- (aa);
\node at (7.45,1.7) {$A$};
\node at (8.7,-0.4) {$B$};
\node at (4.3,-0.4) {$C$};
\end{tikzpicture}
\caption{Tournaments made of three transitive blocks with the given numbers of vertices. Left: $\tr=\TR=2n$ and $\gamma=2$. Right: $\tr=2$ and $\TR=n+1$.}
\label{fig:blocks}
\end{figure}

A transitive set cannot meet all three blocks, and the union of two blocks is transitive. So the maximal transitive sets are
the unions of two blocks. If all blocks have $n$ vertices, then $\tr(T)=\TR(T)=2n$. No vertex beats all others, but the first
vertices of $A$ and $C$ together form a dominating set. So $\gamma(T)=2$. If $A$ has $n$ vertices and $B$ and $C$ have one
vertex each, then $\tr(T)=2$ and $\TR(T)=n+1$. Tournaments with two such additional vertices already occur in a paper of Moon
\cite{Moon} from 1971, who counted maximal transitive subtournaments.

Problem 4 of \cite[p.~170]{RMHH} asks for the least numbers of vertices of tournaments with $\ir(T)=4$ and with $\ir(T)=5$.
The first number is $19$, and both halves of the proof are in \cite{RMHH}. We have $\ir(T)\le\gamma(T)$ by \cite[Corollary
2]{RMHH}, and $\gamma(T)\le3$ for all tournaments with fewer than $19$ vertices by \cite[Theorem 5]{RMHH}. On the other hand,
$\ir(\QR_{19})=4$ is stated in \cite[p.~168]{RMHH}, and our programs confirm it. The second number is not known. It is at
least $48$ because of \cite[Corollary 7]{RMHH}, and at most $67$, because a computation gives $\ir(\QR_{67})=5$.

\section{Programs}\label{sec:programs}

Three statements in this paper rest on a computation: that the two examples in Section~\ref{sec:unfolding} are the only ones
of their size, the result of the search in Remark~\ref{rem:hereditary}, and the equations $\ir(\QR_{19})=4$ and
$\ir(\QR_{67})=5$ at the end of Section~\ref{sec:tournaments}.

The Python programs \file{verify.py} and \file{second\_check.py} check the examples and the theorems on small cases. They
need no other packages and less than a minute each, and they share no code. The first one works from the definitions and
tries all sets, all functions with small values or all small graphs. The second one carries out the steps of the proofs for
many graphs and tournaments. Both read the examples from the file \file{examples.json}.

The program \file{unfolding\_search.c} makes the two searches in Section~\ref{sec:unfolding}. It reads a list of graphs, for
example from the program \file{geng} of McKay and Piperno \cite{MP}. Among the $261080$ connected graphs with nine vertices
there are $10601$ all of whose induced subgraphs are unfolding, and all of these are strong unfolding. By a theorem of Abdi
and Schwarcz \cite[Theorem 1]{AS} it is enough to test finitely many vectors $x$ for every graph.

\section{What stays open}\label{sec:open}

Problem $1'$ of \cite{KMMP} is open, see Remark~\ref{rem:hereditary}. So are the second half of Problem 4 and Problem 5 of
\cite{RMHH}: the least orders of tournaments with $\ir(T)=5$ and with $\gamma(T)=5$ lie between $48$ and $67$. We do not know
which connected digraphs satisfy $\pack(D)=\frac43\dom(D)$. For broadcasts one can also ask how much an edge can change
$\gamma_b$ in a graph with $n$ vertices. A path with $n=4q+1$ vertices has $\gamma_b=\lceil n/3\rceil$. If we join its
vertices number $q+1$ and $3q+1$, the first of them has distance at most $q+1$ from all others. So the change can be at least
$n/12-1$.

\section*{Acknowledgments}

The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full
responsibility for the contents.

\end{document}